\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Quotients of expansive actions of the discrete Heisenberg group are expansive},pdfauthor={August Norman}}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}\newcommand{\T}{\mathbb T}
\newcommand{\Hei}{\mathsf H}
\DeclareMathOperator{\Bd}{Bd}
\title{Quotients of expansive actions of the discrete Heisenberg group are expansive}
\author{August Norman}\date{30 December 2026; revised 2 January 2027}
\begin{document}\maketitle\emergencystretch=3em
\begin{abstract}
Let the discrete Heisenberg group act expansively by automorphisms on a compact abelian group $X$, and let $Y$ be a closed invariant subgroup. We prove that the induced action on $X/Y$ is expansive. This answers Problem 5.26 of Lind and Schmidt's survey (2015) and is a case of a conjecture of Chung and Li. The proof covers every group that contains the product of the Heisenberg group and some $\Z^k$ with finite index. The theorem has been checked in the proof assistant Lean. The proof and the text were generated by an AI model.
\end{abstract}

\section{Introduction}
An action of a group $\Gamma$ by automorphisms of a compact abelian group $X$ is \emph{expansive} if there is a neighbourhood $U$ of $0$ with $\bigcap_{\gamma\in\Gamma}\gamma U=\{0\}$. The restriction of an expansive action to a closed invariant subgroup $Y$ is clearly expansive. Whether the action on $X/Y$ is expansive is harder. Let $\Hei$ be the discrete Heisenberg group, generated by $x,y,z$ with $z$ central and $yx=zxy$. Lind and Schmidt ask:
\begin{quote}
\textbf{Problem 5.26 of \cite{LS}.} If $\alpha$ is an expansive action of $\Hei$ on a compact abelian group $X$, and if $Y$ is a closed $\alpha$-invariant subgroup of $X$, then must the quotient action of $\alpha$ on $X/Y$ be expansive?
\end{quote}

\begin{theorem}\label{main}
Let $\Gamma$ be a group with a homomorphism $\Hei\times\Z^k\to\Gamma$, for some $k\ge0$, whose image has finite index. If $\Gamma$ acts expansively by automorphisms on a compact abelian group $X$ and $Y$ is a closed $\Gamma$-invariant subgroup, then the induced action on $X/Y$ is expansive.
\end{theorem}

\noindent\textbf{Earlier work.} For $\Gamma=\Z^d$ the statement is due to Schmidt \cite{Schmidt}. Chung and Li \cite[Conjecture 3.6]{CL} conjectured it for all amenable $\Gamma$ whose integral group ring is left noetherian, and for all compact groups $X$, not only abelian ones; they note that the abelian case is enough. Bhattacharya \cite{Bh} disproved this for polycyclic groups, with an action on $\T^3$. His paper does not treat quotients of actions of nilpotent groups. We know of no earlier proof of Theorem \ref{main}.

\medskip\noindent\textbf{The Lean proof.} Theorem \ref{main} is checked in Lean 4 with Mathlib. The files are in the folder \texttt{lean} that accompanies this paper, also at \url{https://github.com/purritolover/open-problems/tree/main/results/heisenberg-expansive-quotients}. The proof below follows the same steps, written for people, with small differences in the details. An earlier version of this paper had a longer proof, which quoted Chung and Li's description of expansive actions by $\ell^1$-modules \cite[Theorem 3.1]{CL} and the symmetry of the $\ell^1$-algebras of nilpotent groups \cite{LP}. The present proof does not need them. It uses standard facts only: Pontryagin duality for compact groups, noetherian group rings, the Hahn--Banach theorem, and flatness of torsion-free modules over a principal ideal domain.

\medskip\noindent\textbf{Idea of the proof.} Expansiveness of $X$ means that the character group $M$ of $X$ is finitely generated and carries no nonzero functional that is bounded on every orbit. We must pass this property to submodules. A bounded functional can be turned into an eigenvector of the central elements by a compactness argument, and a form of the Artin--Rees lemma lets us replace the central elements by scalars. What remains is the twisted group algebra of $\Z^2$. If the twist is a root of unity, everything is finite-dimensional up to scalars. If not, twisted $\ell^1(\Z^2)$ behaves like a flat module, for an elementary reason.

\section{Bounded functionals}
Put $G=\Hei\times\Z^k$. If $\Gamma_0$ is a subgroup of finite index in $\Gamma$, then an action of $\Gamma$ is expansive if and only if its restriction to $\Gamma_0$ is: if $\bigcap_{\gamma\in\Gamma}\gamma U=\{0\}$ and $\Gamma=\bigcup_{i}r_i\Gamma_0$ is a finite union, then $\bigcap_ir_i^{-1}U$ is a neighbourhood that works for $\Gamma_0$. So it is enough to treat $\Gamma=G$.

Modules are left modules. The rings $\Z G$ and $\C G$ are noetherian, by the usual Hilbert basis argument applied to a chain of subgroups with cyclic quotients. For a $\C G$-module $V$ let $\Bd(V)$ be the space of linear functionals $\varphi\colon V\to\C$ such that $\sup_{g\in G}|\varphi(gv)|<\infty$ for every $v\in V$. If $V'$ is a quotient of $V$, then $\Bd(V')\subset\Bd(V)$.

\begin{proposition}\label{trans}
Let $G$ act on a compact abelian group $X$ with character group $M$.
\begin{enumerate}
\item If the action is expansive, then $M$ is finitely generated over $\Z G$ and $\Bd(\C\otimes_\Z M)=0$.
\item If $M$ is finitely generated over $\Z G$ and $\Bd(\C\otimes_\Z M)=0$, then the action is expansive.
\end{enumerate}
\end{proposition}
\begin{proof}
Write characters additively, with values in $\R/\Z$, and let $\|\cdot\|$ be the distance to $0$ in $\R/\Z$. Every neighbourhood $U$ of $0$ in $X$ contains a set $\{x:\|\chi(x)\|<\varepsilon\text{ for }\chi\in S\}$ with $S\subset M$ finite and $\varepsilon>0$.

(1) Let $U$ show that the action is expansive, and take $S$ and $\varepsilon$ as above. If all characters $g\chi$ with $\chi\in S$ vanish at $x$, then the orbit of $x$ lies in $U$, so $x=0$. A group of characters that separates points is all of $M$, so $S$ generates $M$. If $\Bd(\C\otimes M)\ne0$, then taking a real or imaginary part gives a nonzero additive map $\varphi\colon M\to\R$ that is bounded on orbits. For small $s>0$ the homomorphism $s\varphi$ mod $\Z$ is evaluation at a point $x\in X$, by duality. It is nonzero, and its orbit lies in $U$ when $s$ is small, a contradiction.

(2) Let $\chi_1,\dots,\chi_n$ generate $M$, and let $r_1,\dots,r_m\in(\Z G)^n$ generate the module of relations between them. Let $\varepsilon>0$ be so small that $\varepsilon\|r_j\|_1<1$ for all $j$. If the action is not expansive, there is $x\ne0$ with $\|(g\chi_i)(x)\|<\varepsilon$ for all $g$ and $i$. Let $u_i(g)\in(-\varepsilon,\varepsilon)$ represent $(g\chi_i)(x)$, and let $\Phi\colon(\Z G)^n\to\R$ be the additive map that sends $g$ in the $i$th coordinate to $u_i(g)$. For each $g$ the number $\Phi(gr_j)$ is an integer, since $gr_j$ is a relation, and its absolute value is less than $1$. So $\Phi$ vanishes on all relations and defines an additive map $\varphi\colon M\to\R$ with $\varphi(\chi)\equiv\chi(x)$ mod $\Z$. It is bounded on orbits, and nonzero as $x\ne0$. Its linear extension is a nonzero element of $\Bd(\C\otimes M)$.
\end{proof}

Let $M$ and $N\subset M$ be the character groups of $X$ and $X/Y$. As $\C\otimes N\subset\C\otimes M$, and $N$ is finitely generated if $M$ is, Theorem \ref{main} follows from:

\begin{theorem}\label{alg}
Let $V$ be a finitely generated $\C G$-module with $\Bd(V)=0$. Then $\Bd(W)=0$ for every submodule $W$ of $V$.
\end{theorem}

\section{Making central elements scalar}
\begin{lemma}\label{eigen}
Let $V$ be a finitely generated $\C G$-module, and let $c\in G$ act on $V$ by a map that commutes with $G$. If $\Bd(V)\ne0$, there are $\zeta\in\C$ with $|\zeta|=1$ and $0\ne\varphi\in\Bd(V)$ with $\varphi(cv)=\zeta\varphi(v)$ for all $v$.
\end{lemma}
\begin{proof}
Let $v_1,\dots,v_n$ generate $V$. With the norm $\|\varphi\|=\sup_{g,i}|\varphi(gv_i)|$, $\Bd(V)$ is a Banach space, and for each $v$ there is $C_v$ with $|\varphi(gv)|\le C_v\|\varphi\|$ for all $g$ and $\varphi$. The map $(T\varphi)(v)=\varphi(cv)$ is a surjective isometry of $\Bd(V)$. Its spectrum is a nonempty subset of the unit circle, so it consists of approximate eigenvalues. So there are $\zeta$ with $|\zeta|=1$ and $\varphi_j$ with $\|\varphi_j\|=1$ and $\|T\varphi_j-\zeta\varphi_j\|\to0$. Choose $g_j,i_j$ with $|\varphi_j(g_jv_{i_j})|\ge\frac12$ and put $\psi_j(v)=\varphi_j(g_jv)$. As $|\psi_j(gv)|\le C_v$, the $\psi_j$ converge pointwise along an ultrafilter to some $\varphi\in\Bd(V)$. It is not zero, because $i_j$ takes finitely many values. Finally $|\psi_j(cv)-\zeta\psi_j(v)|=|(T\varphi_j-\zeta\varphi_j)(g_jv)|\le C_v\|T\varphi_j-\zeta\varphi_j\|\to0$.
\end{proof}

\begin{lemma}\label{AR}
Let $V$ be a noetherian module, $d$ an endomorphism of $V$ that maps every submodule into itself, and $W\subset V$ a submodule. Then $W\cap d^nV\subset dW$ for some $n$.
\end{lemma}
\begin{proof}
Let $U$ be a maximal submodule with $U\cap W=dW$. The submodules $\{v:d^nv\in U\}$ increase with $n$, so they are constant from some $n$ on. We claim that $(U+d^nV)\cap W=dW$; then $d^nV\subset U$ by maximality, which proves the lemma. Let $w=u+d^nv\in W$ with $u\in U$. Then $d^{n+1}v=dw-du\in U$, so $d^nv\in U$ by the choice of $n$, and $w\in U\cap W=dW$.
\end{proof}

\begin{lemma}\label{layer}
Let $V$ be a finitely generated $\C G$-module with $\Bd(V)=0$, and let $c\in G$ act on $V$ by a map that commutes with $G$. Suppose that for every quotient $V'$ of $V$ on which $c$ acts by a scalar of modulus $1$, $\Bd$ vanishes on all submodules of $V'$. Then $\Bd$ vanishes on all submodules of $V$.
\end{lemma}
\begin{proof}
Suppose $\Bd(W)\ne0$. Take $\zeta$ and $\varphi\in\Bd(W)$ from Lemma \ref{eigen}, and let $dv=cv-\zeta v$. Then $\varphi(dW)=0$, so $\varphi$ vanishes on $W\cap d^nV$ for some $n$, by Lemma \ref{AR}. We show that if $\varphi$ vanishes on $W\cap d^{m+1}V$, then it vanishes on $W\cap d^mV$; so $\varphi=0$, a contradiction. Let $K=\{v:d^mv\in d^{m+1}V\}$ and $V'=V/K$. On $V'$ the element $c$ acts by $\zeta$. The functional $v\mapsto\varphi(d^mv)$ on $\{v:d^mv\in W\}$ vanishes on the part in $K$, so it gives an element of $\Bd$ of a submodule of $V'$. By hypothesis it is zero.
\end{proof}

Apply Lemma \ref{layer} to $z$ and to the generators $t_1,\dots,t_k$ of $\Z^k$, one after the other. This reduces Theorem \ref{alg} to modules $V$ on which $z$ acts by a scalar $\zeta$ and each $t_j$ by a scalar, all of modulus $1$. Then each $g\in G$ acts as a scalar of modulus $1$ times some $x^my^n$, and $yx=\zeta xy$ on $V$.

\medskip\noindent\textbf{Case 1: $\zeta^q=1$ for some $q\ge1$.} Then $x^q$ and $y^q$ commute with $G$ on $V$, and by Lemma \ref{layer} we may assume that they act by scalars of modulus $1$. Now each orbit $Gv$ consists of multiples, by scalars of modulus $1$, of the finitely many vectors $x^iy^jv$ with $0\le i,j<q$. So every functional is bounded on orbits. Then $\Bd(V)=0$ gives $V=0$, and $W=0$.

\section{The case in which \texorpdfstring{$\zeta$}{zeta} is not a root of unity}
Let $A=\C\langle x^{\pm1},y^{\pm1}\rangle/(yx-\zeta xy)$, and let $B\supset A$ be the space of sums $\sum b_{mn}x^my^n$ with $\sum|b_{mn}|<\infty$, with the $\ell^1$-norm. $A$ acts on $B$ from both sides, and the multiplications by $x^my^n$ are isometries. $V$ is a finitely generated $A$-module.

\begin{proposition}\label{null}
Let $V$ be an $A$-module. If $B\otimes_AV=0$, then $\Bd(V)=0$. If $V$ is finitely generated and $\Bd(V)=0$, then $B\otimes_AV=0$.
\end{proposition}
\begin{proof}
If $\varphi\in\Bd(V)$, then $b\otimes v\mapsto\sum b_{mn}\varphi(x^my^nv)$ is well defined on $B\otimes_AV$, and $1\otimes v\mapsto\varphi(v)$. This proves the first statement.

Let $\Bd(V)=0$, let $V=A^n/J$, and let $D=BJ\subset B^n$ be the span of the products $bj$. Then $B\otimes_AV=B^n/D$. If $D$ is not dense, there is a continuous functional $\ell\ne0$ on $B^n$ that vanishes on $D$. It induces a functional on $V$, which is bounded on orbits because left translations are isometries, and not zero because $A^n$ is dense in $B^n$. So $D$ is dense. Choose $u_i\in D$ close to the standard basis vectors $e_i$. The map $(b_i)\mapsto\sum b_iu_i$, defined by twisted convolution, is close to the identity of $B^n$, so it is invertible. Its image lies in $D$. So $D=B^n$.
\end{proof}

It remains to show that $B\otimes_AV=0$ implies $B\otimes_AW=0$ for submodules $W$ of $V$.

\begin{lemma}\label{tf}
If $b\in B$, $a\in A$ and $ba=0$, then $b=0$ or $a=0$.
\end{lemma}
\begin{proof}
Suppose $a,b\ne0$. Multiplying $b$ by some $x^my^n$ we may assume that its coefficient $\beta$ at $1$ is not $0$. Let $F_N=[0,N)^2\cap\Z^2$, and for $g=(m,n)\in F_N$ let $w_g$ be the restriction of $x^my^nb$ to $F_N$. The matrix with rows $w_g$ has diagonal entries of modulus $|\beta|$, and its rows and columns have $\ell^1$-norm at most $\|b\|_1$, so its norm as an operator on $\ell^2(F_N)$ is at most $\|b\|_1$. Comparing with the Hilbert--Schmidt norm, its rank is at least $|\beta|^2N^2/\|b\|_1^2$. Let $a$ be supported in $[-r,r]^2$. If $w$ is in the span of the $w_g$, then $w$ is the restriction of some $u$ with $ua=0$, so $wa$ is supported in $[-r,N+r)^2$ without $[r,N-r)^2$, a set with $8rN$ elements. For large $N$ this is less than the rank, so there is such a $w\ne0$ with $wa=0$. But $w\in A$, and $A$ has no zero divisors: compare the lexicographically largest terms.
\end{proof}

Let $K=\C[x]$, a principal ideal domain, and let $\tau$ be the map $b\otimes v\mapsto by\otimes y^{-1}v$ of $B\otimes_KV$. It is well defined, because $(bx)y\otimes y^{-1}v$ and $by\otimes y^{-1}xv$ both equal $\zeta^{-1}byx\otimes y^{-1}v$. As $x$ is invertible on both factors,
\begin{equation}\label{coinv}
B\otimes_AV=(B\otimes_KV)/(\tau-1)(B\otimes_KV).
\end{equation}

\begin{lemma}\label{fixed}
Let $S$ be an $A$-module that is torsion-free over $K$. If $t\in B\otimes_KS$ and $\tau t=t$, then $t=0$.
\end{lemma}
\begin{proof}
A finitely generated torsion-free $K$-module is free, so $t=\sum_{i=1}^rb_i\otimes s_i$ with $s_1,\dots,s_r$ linearly independent over $K$. Let $E\subset B$ be the set of all $b$ such that $bp$ lies in the $K$-span of $b_1,\dots,b_r$ for some nonzero $p\in K$. Then $B/E$ is torsion-free, hence flat over $K$. In $B/E\otimes_KS$ we have $\sum_i\overline{b_iy}\otimes y^{-1}s_i=\tau t=t=0$. As the $y^{-1}s_i$ are linearly independent and $B/E$ is flat, $\overline{b_iy}=0$, that is, $b_iy\in E$. It follows that $Ey\subset E$. So $b_i,b_iy,\dots,b_iy^r$ lie in $E$, which has rank at most $r$ over $K$. So $\sum_jb_iy^jp_j(x)=0$ with $p_j\in K$ not all $0$. By Lemma \ref{tf}, $b_i=0$.
\end{proof}

\begin{lemma}\label{step}
Let $W\subset V$ be $A$-modules with $V/W$ torsion-free over $K$. If $B\otimes_AV=0$, then $B\otimes_AW=0$.
\end{lemma}
\begin{proof}
By Lemma \ref{tf}, $B$ is torsion-free over $K$, hence flat, so $B\otimes_KW\subset B\otimes_KV$. Let $w\in B\otimes_KW$. By \eqref{coinv}, $w=\tau u-u$ with $u\in B\otimes_KV$. The image of $u$ in $B\otimes_KV/W$ is fixed by $\tau$, so it is $0$ by Lemma \ref{fixed}. So $u\in B\otimes_KW$. Now use \eqref{coinv} for $W$.
\end{proof}

\begin{proof}[End of the proof of Theorem \ref{alg}]
Let $W\subset V$ with $B\otimes_AV=0$. Let $V_1$ be the set of all $v\in V$ with $p(x)v\in W$ for some nonzero polynomial $p$. It is an $A$-submodule, and $V/V_1$ is torsion-free over $\C[x]$. So $B\otimes_AV_1=0$ by Lemma \ref{step}.

We claim that $V_1/W$ is torsion-free over $\C[y]$. Suppose not. Then there is $0\ne s\in V_1/W$ with $q(y)s=0$ for some nonzero polynomial $q$, and $p(x)s=0$ for some $p\neq 0$. The elements killed by some nonzero polynomial in $y$ form an $A$-submodule. So, replacing $s$ by $r(x)s$ for a suitable factor $r$ of $p$, we may assume that $xs=\lambda s$ with $\lambda\in\C$. Here $\lambda\ne0$, as $x$ is invertible. Then $x(y^js)=\zeta^{-j}\lambda y^js$. The numbers $\zeta^{-j}\lambda$ are distinct, so the $y^js$ are linearly independent over $\C$. This contradicts $q(y)s=0$.

Exchanging $x$ and $y$ replaces $\zeta$ by $\zeta^{-1}$ and changes nothing else in the argument. So Lemma \ref{step} applies to $W\subset V_1$ over $\C[y]$ and gives $B\otimes_AW=0$. By Proposition \ref{null}, $\Bd(W)=0$.
\end{proof}

\section{Remarks}
\textbf{An open question.} Is the statement of Theorem \ref{main} true for every finitely generated nilpotent group? We do not know. Sections 2 and 3 use little about $G$. The last section is special to $\Hei\times\Z^k$: it needs that no nonzero element of $V/W$ is torsion for both $x$ and $y$.

\smallskip\noindent\textbf{How this was made.} August Norman directed the project, chose to pursue the question, and released this note. Anthropic's Claude (Opus 5.6) proposed the question, found the proof, and wrote the text and the Lean files.


\begin{thebibliography}{99}\itemsep=2pt
\bibitem{Bh} S. Bhattacharya, \emph{Ergodicity of algebraic actions of nilpotent groups}, \href{https://arxiv.org/abs/1706.05647}{arXiv:1706.05647} (2017).
\bibitem{CL} N.-P. Chung and H. Li, \emph{Homoclinic groups, IE groups, and expansive algebraic actions}, Invent. Math. \textbf{199} (2015), 805--858, \href{https://arxiv.org/abs/1103.1567}{arXiv:1103.1567}. Numbering as in the arXiv version.
\bibitem{LP} H. Leptin and D. Poguntke, \emph{Symmetry and non-symmetry for locally compact groups}, J. Funct. Anal. \textbf{33} (1979), 119--134.
\bibitem{LS} D. Lind and K. Schmidt, \emph{A survey of algebraic actions of the discrete Heisenberg group}, Russian Math. Surveys \textbf{70} (2015), 657--714, \href{https://arxiv.org/abs/1502.06243}{arXiv:1502.06243}.
\bibitem{Schmidt} K. Schmidt, \emph{Automorphisms of compact abelian groups and affine varieties}, Proc. London Math. Soc. (3) \textbf{61} (1990), 480--496.
\end{thebibliography}
\end{document}